\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.9in,bottom=.98in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={The covering number C(18,11,4) is 19}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\begin{document}
\begin{center}
{\LARGE The covering number $C(18,11,4)$ is 19\par}
\medskip
{\large\href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 22 December 2026\quad$\cdot$\quad Version 1.0}
\end{center}
\begin{center}\textbf{Abstract}\end{center}
\vspace{-.6em}
\begin{quotation}
\noindent
We give a computer-assisted proof that $C(18,11,4)=19$. In any
covering with 18 blocks, a least frequent pair occurs five or six times.
We enumerate the two families of blocks through the endpoints and
test their possible alignments. In the fivefold case the point degrees
determine the last block. In the sixfold case two blocks remain.
Every surviving alignment either leaves an uncovered quadruple
through a point that cannot occur again or forces at least twelve
points into one block of size eleven.
\end{quotation}

\section{Construction and pair multiplicities}
Write $C(v,k,t)$ for the least number of $k$-subsets of a $v$-set
needed to cover every $t$-subset.
\begin{theorem}
$C(18,11,4)=19$.
\end{theorem}
The upper bound is due to Jan de Heer~\cite{data}. The following
blocks use $\mathtt{A},\ldots,\mathtt{I}$ for $10,\ldots,18$.
Their four-subsets have union of size $\bin{18}{4}=3{,}060$.
\begin{center}
\newlength{\blockwidth}
\settowidth{\blockwidth}{\texttt{123456789GI~~~123456ABCHI~~~123456DEFGH~~~1234789BCFH}}
\begin{minipage}{\blockwidth}
\begin{verbatim}
123456789GI   123456ABCHI   123456DEFGH   1234789BCFH
123478ADEFI   12349ABCDEG   1256789ADEH   125678ABCFG
12569BCDEFI   1278BCDEGHI   1289ACEFGHI   34567ABEGHI
34567CDFGHI   345689CEGHI   35789ABCDEF   3689ABDFGHI
4589ABDFGHI   46789ABCDEF   79ABCDEFGHI
\end{verbatim}
\end{minipage}
\end{center}
It suffices to exclude a covering with 18 blocks. We may pad a smaller
family and allow repeated blocks throughout. Let $d(S)$ count the blocks
containing $S$, writing $d(xy)$ for $d(\{x,y\})$, and similarly for
points and triples. The blocks through $x$ with $x$ removed form its
\emph{link}, a triple covering on 17 points with block size 10.
Gordon's notes~\cite{lower} credit Li and van Rees with
$C(17,10,3)=11$. We verify the lower bound independently
in Section~\ref{link}. Hence $d(x)\ge11$ for every point, with equality
throughout since there are $18\cdot11$ incidences.
Krug notes this regularity for the present problem~\cite{krug}.
Gippini Requeijo~\cite{links} studies the use of minimum-degree links.
Here we align two links as in~\cite{earlier}. The main additional
difficulty is that two blocks may remain after this alignment.

Let $h=\min_{x\ne y}d(xy)$. Averaging at a point gives
$h\le\lfloor110/17\rfloor=6$. The common blocks through a minimizing
pair, with the pair deleted, cover all pairs of the remaining 16 points
by nine-sets. We next show that at least five such sets are needed.

\newpage
\section{Common rows and extensions}
Suppose four rows of size nine cover all pairs on 16 points. Every
point lies in at least two rows, since one row gives only eight
partners. Of the 36 positions only four are in excess of this minimum.
Hence at least twelve points have two-element row supports. These
supports meet pairwise. Either they share a row or they lie in a
triangle. Indeed, a support meeting $ab$ and $ac$ but avoiding $a$
must be $bc$, and every support must then meet all three edges.
In the first case one row contains at least twelve points. In the
second the fourth row contains at most four. Both are impossible.
Padding deals with fewer rows. Consequently $h=5$ or $6$.

Choose $x,y$ with $d(xy)=h$. Write $V$ for the other 16 points.
After deleting $x,y$ the rows split as follows.
\begin{center}
\begin{tabular}{@{}lcrr@{}}
\toprule
Family on $V$ & Row size & $h=5$ & $h=6$ \\
\midrule
$A$, through both points &9&5&6\\
$X$, through $x$ alone &10&6&5\\
$Y$, through $y$ alone &10&6&5\\
Residual, through neither &11&1&2\\
\bottomrule
\end{tabular}
\end{center}
Use $A_i$ for the set of rows of $A$ containing $i\in V$, and
similarly for $X_i,Y_i$. Put $a_i=|A_i|$, $b_i=|X_i|$ and $c_i=|Y_i|$.
The \emph{type} of $i$ is the entire set $A_i$. Its size satisfies
$a_i\ge2$. The common arrays are precisely the multisets of 16
pairwise intersecting supports with each row used nine times.
Up to row and point permutations there are two arrays for $h=5$
and $39{,}901$ for $h=6$. Section~\ref{enum} details the enumeration.

\lead{An extension through one endpoint}
For fixed $A$, list all possible $X$. The list for $Y$ is the same.
We require $a_i+b_i\ge h$. Every triple of $V$ missed by $A$ must
lie in an $X$ row to cover that triple together with $x$. Moreover
\begin{equation}\label{t}
 t_{ij}=|A_i\cap A_j|+|X_i\cap X_j|=d(xij)\ge2 .
\end{equation}
Indeed a block on a fixed triple contains only eight of its fifteen
possible fourth points. Alternatively, if $i,j$ share
only one common row, a point outside it forces a side row through both. The sixfold case allows stronger
restrictions, given in Section~\ref{six}.

\lead{Aligning two extensions}
We identify extensions under row permutations and permutations of
points within each type. To recover their relative positions, fix $X$
and run over all type-preserving bijections $p$ to the points of $Y$.
If $f,g$ carry the original point labels to the chosen representatives
of $X,Y$, respectively, the required map is $p=g\circ f^{-1}$.
Equal columns still represent distinct points. The residual degree of $i$ is
\begin{equation}\label{degree}
 r_i=11-a_i-b_i-c_{p(i)}.
\end{equation}
It must be between zero and $h-4$. Also $\sum_i r_i=11(h-4)$.

\newpage
\section{Counting quadruples before aligning the points}
For $S\subset V$ of size one or two and a multiset $P$ of $4-|S|$
types, let $\mathcal Q(S,P)$ consist of the four-sets missed by $A$
that contain $S$ and whose remaining points have types $P$.
Let $M_X(S,P)$ count those also missed by $X$. Write $H_Y(S,P)$
for the number in $\mathcal Q(S,P)$ covered by $Y$.

\begin{lemma}\label{test}
If no residual row contains $S$, a covering requires
\[
 M_X(S,P)\le H_Y(p(S),P)\qquad\text{for every }P.
\]
\end{lemma}
\begin{proof}
The type-preserving map $p$ bijects $\mathcal Q(S,P)$ with
$\mathcal Q(p(S),P)$. Every four-set counted on the left must map
to a four-set counted on the right.
\end{proof}

\subsection*{A pair in five blocks}
There is just one residual row $R$. By~\eqref{degree}, it consists
of the eleven points where $a_i+b_i+c_{p(i)}=10$. The other five
points have sum 11. For each type $T$, the number of points of that
type outside $R$ is therefore
\[
 \sum_{i:A_i=T} (a_i+b_i+c_i-10).
\]
This expression is independent of $p$ because $p$ preserves types.
In particular the two sorted lists of side weights within each type
determine how many outside points are needed.

For each pair of such weight profiles we first list all bijections
within each type that satisfy~\eqref{degree}. Discard the profile pair
if any list is empty. For each pair of extensions with those profiles,
test Lemma~\ref{test} for $S=\{i\}$ wherever $i$ is outside $R$.
The relaxed test asks, in each type, whether enough distinct points
on each side have at least one possible outside match. Such matches
need not be simultaneous. The stronger test requires a degree-compatible
bijection in each type passing the inequality at every outside point.

The last three columns count pairs of extensions. We take unequal degree profiles
in one order, since the endpoints can be exchanged. For equal profiles
we take the full ordered product, including the diagonal. The last
column counts pairs admitting the filtered bijections.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$A$ & Extensions & Degree-compatible pairs & Relaxed & Bijections exist\\
\midrule
1 & 86,641 & 399,820,754 & 28,209 & 24,369\\
2 & 22,302 & 56,478,470 & 92,771 & 85,780\\
\midrule
Total & 108,943 & 456,299,224 & 120,980 & 110,149\\
\bottomrule
\end{tabular}
\end{center}
For each of these $110{,}149$ pairs, take products of the filtered lists.
Reject a partial alignment as soon as a quadruple on the aligned points
is missed by $A,X,Y$ and $R$. No product yields a covering.
A second search enumerates perfect matchings of possible point images
and tests all $303{,}713{,}644$ resulting full maps. It gives the same
exclusion. This settles the fivefold case.

\newpage
\section{A pair in six blocks}\label{six}
The choice of $xy$ now matters. For a sixfold pair $uv$ let
$n_j(uv)$ count the points $w\notin\{u,v\}$ with $d(uvw)=j$.
Choose $xy$ maximizing $m=n_2(xy)$. If $m=0$, maximize
$(n_6(xy),n_5(xy))$ lexicographically among the sixfold pairs.

\begin{lemma}\label{triple}
If $m=0$, every triple lies in at least three blocks.
\end{lemma}
\begin{proof}
Suppose $d(uvw)=2$. If two of its pairs, say $uv,uw$, occur at
least seven times each, the union of their block lists has size at
least $7+7-2=12$, exceeding $d(u)=11$. At least two of the three
pairs must consequently be sixfold. Either gives a positive $n_2$.
\end{proof}

At $xy$ the sixteen triple counts are the $a_i$. For each $i$ with
$a_i+b_i=6$, the corresponding list at $xi$ consists of $a_i$
and the fifteen values $t_{ij}$ in~\eqref{t}. Reject an extension
if any such pair improves the chosen maximum. When $m=0$, impose
$t_{ij}\ge3$ for all $i,j$ with $i\ne j$. In particular, if there is
no six among the $a_i$, no six can occur at another sixfold pair.
The same holds for fives when both sixes and fives are absent.
All these tests apply on either side before alignment. In particular,
when $m>0$ we compare only the number of twos. When $m=0$ a smaller
number of sixes permits a larger number of fives.

\lead{A point in at least four side rows}
The 50 entries of $X$ force some $i$ with $b_i\ge4$. Fix one such
point. For $m>0$ any $i$ with $a_i=2$ will do. For every candidate
image $p(i)$, we have
\[
 r_i=11-b_i-(a_i+c_{p(i)})\le5-b_i\le1 .
\]
Even if $i$ belongs to a residual row, it meets at most ten other
points there. Thus for at least five distinct $j\ne i$, no residual
row contains $\{i,j\}$. If $r_i=0$ this holds for all fifteen.

For each unordered pair of extensions, allowing equality, we try each
image of $i$ of the correct type. For $m=0$ we first skip pairs whose
total side weight on the points with $a_j=6$ is less than three times
their number, since $r_j\le2$. For each $j\ne i$ ask whether
\emph{some} image of $j$, different from the chosen image of $i$,
allows Lemma~\ref{test} for $S=\{i,j\}$. At least five points must
pass. For $m=0$ and $b_i=5$ we require all fifteen at this stage.

The preliminary step permits different points to use the same candidate
image. Thus it can only overestimate the number that pass.
We next extend the fixed image injectively within types, enforcing
\eqref{degree} and the count test on at least five actual matches.
The test is compulsory whenever $r_i r_j=0$. For any two aligned
points $u,v$ we also require
\[
 |A_u\cap A_v|+|X_u\cap X_v|+|Y_{p(u)}\cap Y_{p(v)}|
        +\min(r_u,r_v)\ge6,
\]
since the final term bounds the number of residual rows they can share.

Exchanging the endpoints replaces $p$ by $p^{-1}$. The chosen point
may change, but the argument applies to every point with side weight
at least four. Thus retaining one order of the extensions is sufficient.

\newpage
\section{The last two rows}\label{last}
For a full alignment let $\mathcal U$ be the four-sets of $V$ missed
by $A$, $X$ and the aligned $Y$. For $i\in V$ put
\[
  U_i=\bigcup_{\substack{Q\in\mathcal U\\i\in Q}}Q .
\]
In particular $U_i=\varnothing$ if every quadruple through $i$ is covered.

\begin{lemma}\label{local}
If the alignment can be completed, then $U_i=\varnothing$ whenever
$r_i=0$, and $|U_i|\le11$ whenever $r_i=1$.
\end{lemma}
\begin{proof}
Every uncovered quadruple containing $i$ must be covered by a
remaining row through $i$. If there is no such row, no such quadruple
can occur. If there is just one, it must contain their entire union.
\end{proof}

A trial fixes two extensions and an image for the chosen point of
Section~\ref{six}. The column headed \emph{Passed} counts trials surviving
the preliminary test, which still allows reuse of images. A full map
satisfies all the tests of Section~\ref{six}.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & Arrays & Extensions & Trials & Passed & Full maps\\
\midrule
$m>0$ & 7,067 & 7,557,410 & 55,934,838,386 & 22,982,865 & 1,013,480\\
$m=0$ & 32,834 & 17,413,948 & 9,114,637,866 & 9,330,345 & 263,520\\
\midrule
Total & 39,901 & 24,971,358 & 65,049,476,252 & 32,313,210 & 1,277,000\\
\bottomrule
\end{tabular}
\end{center}
Of the $1{,}277{,}000$ full maps, $26{,}942$ have $U_i\ne\varnothing$
at some point of residual degree zero. On each remaining map compute
$M=\max_{i:r_i=1}|U_i|$, taking the empty maximum to be zero.
The complete distribution is
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$M$ & $\le11$ & 12 & 13 & 14 & 15 & 16\\
\midrule
Maps & 0 & 8 & 64 & 101,344 & 683,438 & 465,204\\
\bottomrule
\end{tabular}
\end{center}
Each of these $1{,}250{,}058$ maps forces at least twelve points
into a single eleven-set. Lemma~\ref{local} excludes every map.
This settles $h=6$ and proves Theorem~1.\hfill$\square$

\lead{One of the eight cases with $M=12$}
In array $37187$, record $21592$ of the archived group (records and
points numbered from zero), point $1$ occurs in $3+3+4$ rows. Among
the misses through it are
\[
 \{1,2,6,15\},\quad\{1,2,8,10\},\quad\{1,3,4,7\},\quad\{1,5,9,12\}.
\]
Their union alone has size twelve, while $r_1=1$.

\lead{A separate exact test}
After excluding misses through residual zeros, form a graph on the
points of residual degree one. Join two vertices if some missed
quadruple contains both. Every component must lie in a single residual
row. Conversely, if a union of components contains half the vertices,
put those vertices in one row and the rest in the other. Place each
point of residual degree two in both. The rows have equal size and
$22$ entries in total, and they cover every missed quadruple. The
supplement checks this criterion and also tries the divisions directly.

\newpage
\section{Enumeration}\label{enum}
\lead{Common arrays}
Encode each point support by the integer whose set bits are its rows.
Generate columns in increasing order of weight and then mask, allowing
ties. Keep only supports meeting all earlier ones. Track the unused
capacities of the rows and the remaining weight. With $q$ columns
left, the next weight cannot exceed the remaining average. A row of
residual capacity zero or $q$ forces its bit. For two rows, a sum of
capacities above $q$ forces a future column using both, and a sum
below $q$ forces one using neither. Unequal capacities force use of
the larger without the smaller. Each forced pattern must still occur
in the domain of future columns.

\lead{Row order}
At the first difference between adjacent rows tied on the prefix, the
lower bit takes the one. To see that this keeps a representative, choose
the lexicographically least sorted column list over all permutations
of the rows. A violation would allow an adjacent swap decreasing the
first affected mask. Earlier columns stay fixed, and sorting again can
only decrease the list further or leave it unchanged. At a leaf compare
all row permutations, sorting again within each weight.

\lead{Side enumeration}
For fixed $A$ we process the side columns in order of side weight,
common type and mask. At a given weight we may take the first unused
index within a type, since permuting points of that type preserves $A$.
The row tie rule applies to a least \emph{processing sequence} under
side-row permutations, since they preserve weights and types.
For storage, however, we group the columns by type first, then by
weight and mask. We minimize this second list over all side-row
permutations and remove duplicates. The two orderings need not have
the same minimizer. Only side-row permutations and point permutations
within an exact type are used in either step. The common rows keep
their labels, so the relative maps of Section~2 restore all alignments.

Each unused point has a domain of possible masks. When two columns
are fixed, every future point forming a triple missed by $A$ with
those columns must meet the intersection of their two side supports.
Remove the other choices. We enforce the stated pair and triple
conditions as soon as their data are available. The sum of the
minimum remaining weights cannot exceed the remaining total, nor
can the sum of the maxima be smaller. For a row, count the points
forced to use it and those still able to use it. The remaining
capacity lies between the two counts. Equality at either end fixes
the optional occurrences. All these bounds are necessary even
when rows repeat.

\subsection{Verification of the link bound}\label{link}
Suppose ten blocks of size ten cover all triples on 17 points, padding with
repetitions if necessary. The sum of degrees is $100$, so some point
has degree at most five. Every point has degree at least five by the
four-row argument of Section~2. Deleting a point of degree five from
its five rows therefore gives one of the two five-row common arrays.
The other five ten-sets must cover every triple missed by this array.

For each array assign the sixteen points five-bit supports in these
new rows, in fixed point order. Require total degree at least five,
and at least two meetings per pair, since a single ten-set gives only
eight of the fifteen third points. Apply the triple and row-capacity
tests above. Within each type use nondecreasing masks, with the same
row tie rule. The searches visit $37{,}902{,}824$ and $41{,}947{,}970$
nodes respectively, with no extension. Thus $C(17,10,3)\ge11$.
This computation uses neither the regularity of a putative 18-block
covering nor either endpoint exclusion.

\newpage
\section{Reproducing the computation}
The verification programs and data are in the versioned supplement
\cite{software}. Unpack the archive and run
\begin{center}
\texttt{JOBS=7 bash verify.sh}
\end{center}
Use x86-64 Linux, Bash, GNU coreutils, Python 3.10 or later and GCC
with C++17 support. Keep assertions enabled in both languages.
The driver builds with \texttt{-std=c++17 -O3 -march=native}, adding
\texttt{-mprefer-vector-width=512} in the outer script on x86-64.
Allow 8~GiB of available RAM. A complete run with seven sixfold
workers took 499 seconds on an AMD EPYC 9V74 host with AVX-512,
GCC 14.2 and Python 3.12. The SHA-256 digest of
\texttt{SOURCES.sha256} begins \texttt{a5d705c1bd9770d9}.

\lead{What is checked}
The driver regenerates both common catalogs and verifies the
construction and auxiliary link bound. It compares the fivefold
side lists in two traversal orders and checks the alignment counts
for each omission class. In the sixfold case it compares ten fields
for each of the $39{,}901$ arrays with \texttt{expected/sixfold.tsv}.
For every full map it records the two aligned side masks at each point
before testing the residual rows. It compares these records, with
multiplicity, against \texttt{data/leaves.bin} within each common array.

\lead{Checking the last step alone}
The command \texttt{bash verify.sh terminal} checks the archived
alignments using \texttt{leafcheck.cpp}. It reconstructs $\mathcal U$
by testing all $\bin{16}{4}=1{,}820$ four-sets for each alignment
and computes the unions in Lemma~\ref{local}. This short test checks
the final contradiction only. The full run also checks the generation
of its input and compares the two exact residual tests on every map.

\lead{AI assistance}
OpenAI ChatGPT and Codex developed the arguments, wrote and ran the
verification programs and drafted the text. A separate computational
audit using the same tools produced the local test in Section~\ref{last}.

\end{document}